\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\begin{document}
\title{A symmetry of hesitating walks with marked steps}
\hypersetup{pdftitle={A symmetry of hesitating walks with marked steps},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
Let $a(n;i,j)$ be the number of hesitating walks of length $2n$ in the octant $0\le y\le x$ that start at the origin, end at $(i,0)$, and have $j$ marked steps, where every marked step ends on the diagonal $x=y$. We prove that $a(n;i,j)=a(n;j,i)$. This was conjectured by Burrill, Courtiel, Fusy, Melczer, and Mishna, and the case $i=0$ was known. More precisely, $a(n;i,j)$ is the number of unmarked hesitating walks of length $2n$ in the octant that start at the origin and end at one of the points $(i+j-b,b)$ with $0\le b\le\min(i,j)$. The proof uses the reflection principle with a modified boundary condition on the diagonal. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $e_1=(1,0)$ and $e_2=(0,1)$. A \emph{hesitating walk} of length $2n$ is a sequence of $2n$ steps such that, for $1\le k\le n$, the steps with numbers $2k-1$ and $2k$ form one of the pairs
\[
 (e,0),\qquad (0,-f),\qquad (e,-f)\qquad\text{with } e,f\in\{e_1,e_2\}.
\]
All walks in this note start at the origin and stay in the \emph{octant} $0\le y\le x$. This condition also applies to the points between the two steps of a pair. A \emph{contact} of a walk is a nonzero step that ends on the diagonal $x=y$. Let $w_n(x,y)$ be the number of walks of length $2n$ that end at $(x,y)$, and let $a(n;x,y,m)$ be the number of these walks with $m$ marked contacts. So a walk with $r$ contacts is counted $\binom rm$ times in $a(n;x,y,m)$.

\begin{theorem}\label{thm:main}
For all $n,i,j\ge0$,
\[
 a(n;i,0,j)=\sum_{b=0}^{\min(i,j)}w_n(i+j-b,\,b).
\]
In particular, $a(n;i,0,j)=a(n;j,0,i)$.
\end{theorem}

The symmetry was conjectured by Burrill, Courtiel, Fusy, Melczer, and Mishna \cite[Conjecture~25]{bcfmm}, who checked it for $n\le56$. We use the numbering of the arXiv version. We have not found the formula in the literature. For $i=0$ the theorem says that
\[
 a(n;0,0,j)=w_n(j,0).
\]
This is Conjecture~2 of \cite{bcfmm}. It is equivalent to Conjecture~1 there, which says that $w_n(j,0)$ is the number of hesitating excursions of length $2n$ in the quadrant with switch-multiplicity $j$. This case was proved with an explicit bijection by Courtiel, Fusy, Lepoutre, and Mishna; it follows from Lemma~10 and Proposition~12 of \cite{cflm}. Our proof is computational, and we do not know a bijective proof of the general case.

A remark on the definition is necessary. In \cite{bcfmm} the marked steps are first described as steps that \emph{leave} the diagonal, and then as steps that \emph{end} on the diagonal, because these steps correspond to each other. The recurrence that was used for the computer check in \cite{bcfmm} is for steps that end on the diagonal. For walks that end on the diagonal both numbers of steps are equal. A walk that ends elsewhere has one more step leaving the diagonal. With marked steps leaving the diagonal the symmetry is false for $n=2$: the numbers for $(i,j)=(1,2)$ and $(2,1)$ are $2$ and $1$. With marked steps ending on the diagonal both numbers are $0$. We therefore use the second description, as in the check in \cite{bcfmm}.

For $n=3$ the numbers $a(3;i,0,j)$ with $0\le i,j\le3$ are
\[
\begin{pmatrix}5&10&6&1\\10&11&3&0\\6&3&0&0\\1&0&0&0\end{pmatrix}.
\]
For example, $11=w_3(2,0)+w_3(1,1)=6+5$.

\section{Reflection}\label{sec:reflection}
Put
\[
 S=(1+x+y)\Bigl(1+\frac1x+\frac1y\Bigr)-1=2+x+y+\frac1x+\frac1y+\frac xy+\frac yx,
\]
and let $c(i,j)=c_n(i,j)$ be the coefficient of $x^iy^j$ in $S^n$. Then $c(i,j)=c(j,i)=c(i+j,-j)$. For all integers $x,y$ let
\begin{align*}
 h_n(x,y)={}&c(x,y)-c(x+1,y-1)+c(x+3,y-2)-c(x+4,y-2)\\
 &+c(x+5,y-1)-c(x+5,y)+c(x+4,y+2)-c(x+3,y+3)\\
 &+c(x+1,y+4)-c(x,y+4)+c(x-1,y+3)-c(x-1,y+2).
\end{align*}
This is an alternating sum over the Weyl group of type $G_2$. The symmetries of $c$ give
\begin{equation}\label{eq:anti}
 h_n(y-1,x+1)=-h_n(x,y),\qquad h_n(x+y+1,-y-2)=-h_n(x,y).
\end{equation}
So $h_n$ is antisymmetric under the reflections in the lines $y=x+1$ and $y=-1$, and it vanishes on these lines. Moreover,
\begin{equation}\label{eq:rec}
\begin{aligned}
 h_{n+1}(x,y)={}&2h_n(x,y)+h_n(x-1,y)+h_n(x+1,y)+h_n(x,y-1)+h_n(x,y+1)\\&+h_n(x-1,y+1)+h_n(x+1,y-1).
\end{aligned}
\end{equation}

\begin{theorem}\label{thm:general}
For $0\le y\le x$ and $n,m\ge0$,
\[
 a(n;x,y,m)=\sum_{\substack{\alpha,\beta,\gamma\ge0\\ \alpha+\beta+\gamma=m}}h_n(x+\alpha+\gamma,\;y-\alpha+\beta).
\]
\end{theorem}

For $m=0$ this is the known formula $w_n(x,y)=h_n(x,y)$; it is an instance of the reflection principle for Weyl chambers \cite{gz}, see \cite{liu}. We denote the right side by $H_m(x,y)=H_{n,m}(x,y)$, for all integers $x,y$, and put $H_{-1}=0$. Let
\[
 G_m(x,y)=\sum_{\beta=0}^{m}h_n(x+m-\beta,\,y+\beta)
\]
be the sum of the terms with $\alpha=0$. The terms with $\alpha\ge1$ give
\begin{equation}\label{eq:split}
 H_m(x,y)=G_m(x,y)+H_{m-1}(x+1,y-1).
\end{equation}

\begin{lemma}\label{lem:boundary}
For all integers $x$ and all $m\ge0$,
\begin{align}
 H_m(x,-1)&=0,\label{eq:b1}\\
 H_m(x,x+1)&=H_{m-1}(x+1,x),\label{eq:b2}\\
 H_m(x-1,x+1)&=H_{m-1}(x+1,x-1)+H_{m-1}(x,x)-H_m(x,x).\label{eq:b3}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{eq:anti} we have
\[
 h_n(x+\alpha+\gamma,\,-1-\alpha+\beta)=-h_n(x+\beta+\gamma,\,-1-\beta+\alpha).
\]
Hence exchanging $\alpha$ and $\beta$ changes the sign of the sum $H_m(x,-1)$, and \eqref{eq:b1} follows. By the first equation in \eqref{eq:anti}, with $\beta$ replaced by $m-\beta$, we have $G_m(y-1,x+1)=-G_m(x,y)$. In particular, $G_m(x,x+1)=0$, and \eqref{eq:split} gives \eqref{eq:b2}. Finally, \eqref{eq:split} gives
\[
 H_m(x-1,x+1)-H_{m-1}(x,x)=G_m(x-1,x+1)=-G_m(x,x)=-H_m(x,x)+H_{m-1}(x+1,x-1).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
We use induction on $n$. Let $n=0$ and $0\le y\le x$. The number $h_0(u,v)$ is a sum of twelve terms, each equal to $0$, $1$, or $-1$. For $u\ge0$ and $v\ge-u$ it is $1$ if $u=v=0$ and $0$ otherwise. The point $(u,v)=(x+\alpha+\gamma,\,y-\alpha+\beta)$ satisfies these inequalities, since $u\ge x$ and $u+v=x+y+\beta+\gamma$. It is the origin only if $x=\alpha=\gamma=0$ and $y=\beta=0$. So $H_m(x,y)$ is $1$ for $m=x=y=0$ and $0$ otherwise, as required.

Suppose that the theorem holds for $n$, and write $a_m(q)=a(n;q,m)$, with $a_{-1}=0$ and with $a_m(q)=0$ if $q$ is not in the octant. Then $a_m(q)=H_m(q)$ if $q$ is in the octant. By \eqref{eq:b1} this also holds for $q=(x,-1)$ with $x\ge-1$. Let $p=(x,y)$ be a point of the octant. We consider the last pair of a walk of length $2n+2$ that ends at $p$. Let $q$ be the point before this pair. A pair contains at most one contact: if both steps are nonzero, then the points after the first and after the second step differ by $e_1$ or $e_2$, so they are not both on the diagonal. The walks with a last pair without a contact contribute $a_m(q)$. The walks with a last pair with a contact contribute $a_m(q)+a_{m-1}(q)$, since the contact can be unmarked or marked. By \eqref{eq:rec}, $H_{n+1,m}(p)$ is obtained from $H_m=H_{n,m}$ by
\begin{equation}\label{eq:target}
\begin{aligned}
 H_{n+1,m}(x,y)={}&2H_m(x,y)+H_m(x-1,y)+H_m(x+1,y)+H_m(x,y-1)+H_m(x,y+1)\\&+H_m(x-1,y+1)+H_m(x+1,y-1).
\end{aligned}
\end{equation}

If $x\ge y+2$, then the last pair contains no contact, the point between its two steps is in the octant for all eight pairs, and the sum of the numbers $a_m(q)$ is the right side of \eqref{eq:target}.

If $x=y+1$, then the only point on the diagonal that a nonzero step of the last pair can reach is $p+e_2$, after the first step. The pair $(e_2,-e_2)$ has a contact there and starts at $q=p$. It contributes $H_m(p)+H_{m-1}(p)$. The pair $(e_1,-e_2)$ would start at $(x-1,y+1)=(y,y+1)$, which is not in the octant, so it contributes nothing. The corresponding term in \eqref{eq:target} is $H_m(y,y+1)$, and it is equal to $H_{m-1}(y+1,y)=H_{m-1}(p)$ by \eqref{eq:b2}. The other pairs contribute the corresponding terms of \eqref{eq:target}.

If $x=y$, then $p+e_2$ is not in the octant. The possible pairs are $(e_2,0)$, $(0,-e_1)$, $(e_1,-e_1)$, and $(e_2,-e_1)$, and each of them contains a contact. They start at $(x,x-1)$, $(x+1,x)$, $(x,x)$, and $(x+1,x-1)$. The number of walks is the sum of $H_m(q)+H_{m-1}(q)$ over these four points. On the other hand, by \eqref{eq:b2} and \eqref{eq:b3} the remaining terms of \eqref{eq:target} are
\begin{gather*}
 H_m(x-1,x)=H_{m-1}(x,x-1),\qquad H_m(x,x+1)=H_{m-1}(x+1,x),\\
 H_m(x,x)+H_m(x-1,x+1)=H_{m-1}(x+1,x-1)+H_{m-1}(x,x).
\end{gather*}
So the number of walks is the right side of \eqref{eq:target}.
\end{proof}

The idea behind the formula is the following. If every contact has the weight $1+v$, then the generating function $h=\sum_mv^mH_m$ has to satisfy the boundary conditions \eqref{eq:b2} and \eqref{eq:b3}. Near the diagonal they say that $h(x,y)-v\,h(x+1,y-1)$ is antisymmetric under the reflection in $y=x+1$. Since $h$ also has to be antisymmetric under the reflection in $y=-1$, one is led to the operator
\[
 \frac1{(1-v\tau_1)(1-v\tau_2)(1-v\tau_3)}
\]
applied to $h_n$, where $\tau_1,\tau_2,\tau_3$ are the shifts by $(1,-1)$, $(0,1)$, and $(1,0)$. These vectors are the positive roots in one orbit of the Weyl group.

\section{Proof of Theorem~\ref{thm:main}}
By Theorem~\ref{thm:general}, \eqref{eq:split}, and \eqref{eq:b1},
\[
 a(n;i,0,j)=H_j(i,0)=G_j(i,0)+H_{j-1}(i+1,-1)=\sum_{b=0}^{j}h_n(i+j-b,\,b).
\]
Suppose that $j>i$. By the first equation in \eqref{eq:anti},
\[
 h_n(i+j-b,\,b)=-h_n(b-1,\,i+j-b+1).
\]
The right side is the negative of the term for $b'=i+j+1-b$. The map $b\mapsto b'$ is an involution on the integers $b$ with $i+1\le b\le j$, so the sum of these terms is $0$. Hence in all cases
\[
 a(n;i,0,j)=\sum_{b=0}^{\min(i,j)}h_n(i+j-b,\,b).
\]
For $b\le\min(i,j)$ the point $(i+j-b,b)$ is in the octant, so $h_n(i+j-b,b)=w_n(i+j-b,b)$ by the case $m=0$ of Theorem~\ref{thm:general}. This proves Theorem~\ref{thm:main}.

We also checked Theorem~\ref{thm:main} by computer for $n\le14$ by a direct recursion for the numbers of marked walks.

\section{The formal proof}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{7eb7a84206ac6f4deca7cb087fd6f17c888a26a5}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main definitions and statements are the following, with some symbols written in ASCII.
{\footnotesize
\begin{verbatim}
def Marked (n m : Nat) (p : Int x Int) : Type :=
  {q : List Pair x Finset Nat // q.1.length = n /\ Stays Octant q.1 /\
    pos q.1 = p /\ q.2 <= contacts q.1 /\ #q.2 = m}

theorem conjecture_25 (n i j : Nat) :
  Nat.card (Marked n j (i, 0)) = Nat.card (Marked n i (j, 0))

theorem card_marked_formula (n i j : Nat) :
  Nat.card (Marked n j (i, 0)) =
    Nat.card {w : List Pair // w.length = n /\ Stays Octant w /\
      exists b : Nat, b <= min i j /\ pos w = ((i : Int) + j - b, (b : Int))}
\end{verbatim}
}
Here \texttt{Pair} is the type of the eight pairs of steps, \texttt{pos w} is the end point of the walk \texttt{w}, and \texttt{Stays Octant w} says that all points of \texttt{w} after the origin lie in the octant, including the points between the two steps of a pair. The finite set \texttt{contacts w} consists of the positions of the nonzero steps that end on the diagonal, and in the definition of \texttt{Marked} the first symbol \texttt{<=} is the inclusion of finite sets. The file \path{HesitatingMarked.lean} also contains Theorem~\ref{thm:general} (\path{K_eq} and \path{H_sum}) and Lemma~\ref{lem:boundary} (\path{H_bottom}, \path{H_diag}, and \path{H_diag'}). It uses the definitions of walks and the case $m=0$ from the files \path{HesitatingCoeff.lean} and \path{HesitatingWalk.lean} of \cite{liu}. The file \path{Check/HesitatingMarked.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

A search on 25 December 2026 (arXiv, Zenodo, GitHub, the list of papers that cite \cite{bcfmm} in OpenAlex, and the web) found no proof of the conjecture.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{9}
\bibitem{bcfmm} S.~Burrill, J.~Courtiel, \'E.~Fusy, S.~Melczer, and M.~Mishna, \emph{Tableau sequences, open diagrams, and Baxter families}, European J.\ Combin.\ \textbf{58} (2016), 144--165. \url{https://doi.org/10.1016/j.ejc.2016.05.011}; \href{https://arxiv.org/abs/1506.03544v1}{arXiv:1506.03544v1}.
\bibitem{cflm} J.~Courtiel, \'E.~Fusy, M.~Lepoutre, and M.~Mishna, \emph{Bijections for Weyl chamber walks ending on an axis, using arc diagrams and Schnyder woods}, European J.\ Combin.\ \textbf{69} (2018), 126--142. \url{https://doi.org/10.1016/j.ejc.2017.10.003}; \href{https://arxiv.org/abs/1611.04489v3}{arXiv:1611.04489v3}.
\bibitem{gz} I.~M.~Gessel and D.~Zeilberger, \emph{Random walk in a Weyl chamber}, Proc.\ Amer.\ Math.\ Soc.\ \textbf{115} (1992), no.~1, 27--31. \url{https://doi.org/10.1090/S0002-9939-1992-1092920-8}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{liu} Y.~Liu (responsible person), \emph{Hesitating walks in the octant ending on the thick diagonal}, Version~2, Zenodo, 2026. \url{https://doi.org/10.5281/zenodo.25617861}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\end{thebibliography}
\end{document}